\documentclass[11pt,reqno,a4paper]{amsart}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,amssymb,mathtools,booktabs,array,microtype,xcolor}
\microtypesetup{expansion=false}
\usepackage[a4paper,margin=28mm,top=27mm,bottom=25mm,headsep=14pt,headheight=14pt]{geometry}
\definecolor{link}{HTML}{115069}
\usepackage[unicode,colorlinks=true,urlcolor=link,linkcolor=link,citecolor=link,bookmarksnumbered,pdfauthor={Dev Pratap Singh},pdftitle={Prescribed valuations of twisted central values in cyclic towers of prime power degree}]{hyperref}
\allowdisplaybreaks[1]
\newcommand{\Q}{\mathbf Q}
\newcommand{\Z}{\mathbf Z}
\newcommand{\F}{\mathbf F}
\newcommand{\R}{\mathbf R}
\newcommand{\C}{\mathbf C}
\newcommand{\Sh}{\mathrm{Sha}}
\newcommand{\Sel}{\operatorname{Sel}}
\newcommand{\Gal}{\operatorname{Gal}}

\newcommand{\rk}{\operatorname{rank}}

\newcommand{\Tam}{\operatorname{Tam}}
\newcommand{\Nm}{\operatorname{N}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\title[Twisted central values in cyclic towers]{Prescribed valuations of twisted central values in cyclic towers of prime power degree}
\author{Dev Pratap Singh}
\date{31 December 2026}
\begin{document}
\begin{abstract}
We take as given the Birch and Swinnerton-Dyer formula for abelian
varieties over number fields and the finiteness of Tate--Shafarevich
groups, as stated in preprints of December 2026. With these inputs our
earlier constructions of Selmer groups in cyclic extensions become
statements about central values of twists by Dirichlet characters.
Let $E$ be an elliptic curve over the rationals of rank $r$, and $p$
an odd prime such that $E[p]$ is absolutely irreducible with $-1$ in
the image of Galois. For every $k$ and every sequence
$0\le m_1\le\cdots\le m_k$ we find infinitely many even characters
$\chi$ of order $p^k$ such that each character $\psi$ of order $p^j$
in the group generated by $\chi$ has $L(E,\psi,1)\ne0$, and the
normalized value has valuation $r+c+2m_j+\varphi(p^j)t$ at the prime
above $p$. Here $c$ is the $p$-rank of the Tate--Shafarevich group
over the rationals and $t$ is the valuation of the Tamagawa product.
Under trivial Galois action on the $p$-primary Selmer group, no other
profile occurs for fields that are ramified only at primes of good
reduction and split at the bad primes. We treat every prime, including
two, when the base Selmer group is zero, bound from below the number
of cyclic fields in which all twists are nonvanishing, and test the
predictions on exact central values. The examples include cubic fields
with one ramified prime. The constructions are those of the author's
preprints of 28 to 30 December 2026, which have not been refereed.
\end{abstract}
\maketitle

\section{Introduction}

\subsection{Normalized central values}
Let $E$ be an elliptic curve over $\Q$ of conductor $N$, with N\'eron
differential $\omega$. Put
\[
 \Omega=\int_{E(\R)}|\omega|,\qquad \Tam=\prod_{\ell\mid N}c_\ell(E),
\]
integrating over all real components and writing $c_\ell$ for the
Tamagawa numbers. For an even primitive Dirichlet character $\psi$
of conductor $f$ prime to $N$ put
\begin{equation}\label{theta}
 \theta_\psi=\frac{g(\bar\psi)\,L(E,\psi,1)}{\Omega},\qquad
 g(\bar\psi)=\sum_{a\bmod f}\bar\psi(a)e^{2\pi ia/f}.
\end{equation}
This is the normalization of \cite[Definition 13.1]{A}. The number
$\theta_\psi$ lies in the field $\Q(\psi)$ of values of $\psi$ and
$\theta_{\sigma\circ\psi}=\sigma(\theta_\psi)$ for every automorphism
$\sigma$ (Lemma~\ref{rational}). This is classical and unconditional.

Fix a prime $p$ and $k\ge1$. For $1\le j\le k$ write $\zeta_{p^j}$ for a
primitive root of unity of that order and $v_j$ for the valuation of
$\Q(\zeta_{p^j})$ at its prime above $p$, normalized by
$v_j(1-\zeta_{p^j})=1$ if $p^j>2$ and $v_1(2)=1$ if $p^j=2$.
An even primitive character $\chi$ of order $p^k$ cuts out a totally
real cyclic field $L_\chi$ of degree $p^k$. We write $L_j$ for its
subfield of degree $p^j$. A character $\psi$ in the group generated by
$\chi$ has exact order $p^j$ if and only if it factors through
$\Gal(L_j/\Q)$ and not through $\Gal(L_{j-1}/\Q)$.

\subsection{Results}
Our earlier papers \cite{PS,SS,SP,SF,JT} construct cyclic extensions
in which the full $p$-primary Tate--Shafarevich group of an elliptic
curve is prescribed. In \cite{PS,SS,SP} the curve is given. In
\cite{SF,JT} it is a member of a sequence constructed there. These
papers are the author's preprints of 28 to 30 December 2026 and have
not been refereed. The first result translates the most general of
them, \cite[Theorem 1]{SP}, into central values.

\begin{theorem}\label{main}
Let $E/\Q$ be an elliptic curve and $p$ an odd prime such that $E[p]$
is absolutely irreducible and the image of the Galois group on $E[p]$
contains $-1$. Assume Theorem 1.1 of \cite{F} and Theorem 1.1 of
\cite{B}. Put $r=\rk E(\Q)$ and $t=v_p(\Tam)$, and write the finite
group $\Sh(E/\Q)[p^\infty]$ as
\[
 \Sh(E/\Q)[p^\infty]\simeq\bigoplus_{i=1}^{c}\Z/p^{a_i}\Z,\qquad a_i\ge1 .
\]
Fix $k\ge1$.
\begin{enumerate}
\item For every sequence of integers $0\le m_1\le m_2\le\cdots\le m_k$
there are infinitely many even primitive Dirichlet characters $\chi$
of order $p^k$, with pairwise linearly disjoint fields $L_\chi$, such
that for every $1\le j\le k$ and every character $\psi$ of exact order
$p^j$ in the group generated by $\chi$,
\begin{equation}\label{profile}
 L(E,\psi,1)\ne0,\qquad
 v_j(\theta_\psi)=r+c+2m_j+p^{j-1}(p-1)\,t .
\end{equation}
\item These characters can be chosen with the following further
properties. One has $E(L_\chi)=E(\Q)$, and with $m_0=0$ and
\[
 B=\bigoplus_{j=1}^{k}\bigl(\Z/p^{k-j+1}\Z\bigr)^{m_j-m_{j-1}}
\]
the layers satisfy
\begin{equation}\label{layers}
 \Sh(E/L_j)[p^\infty]\simeq
 \bigoplus_{i=1}^{c}\Z/p^{a_i+j}\Z\ \oplus\ p^{k-j}B\oplus p^{k-j}B
 \qquad(0\le j\le k)
\end{equation}
with trivial Galois action. The conductor of $\chi$ is squarefree and
prime to $pN$, the character $\chi$ is trivial at $p$ and at the primes
dividing $N$, and the conductor has exactly $m_k+e$ prime factors,
where $e=c/2$ if $c>0$ or $m_1\ge2$, and $e=1$ if $c=0$ and $m_1\le1$.
\item Conversely, let $\chi$ be an even primitive character of order
$p^k$ whose field $L=L_\chi$ is ramified only at primes of good
reduction and in which every prime dividing $N$ splits completely.
If $\Gal(L/\Q)$ acts trivially on $\Sel_{p^\infty}(E/L)$, then there
are integers $0\le m_1\le\cdots\le m_k$ for which \eqref{profile}
and \eqref{layers} hold. If $p$ also splits completely in $L$, the
conductor of $\chi$ has at least $m_k+c/2$ prime factors.
\end{enumerate}
\end{theorem}

The integer $c$ is even, since the finite group $\Sh(E/\Q)[p^\infty]$
carries a perfect alternating pairing. For example, let $r=c=t=0$,
$p=3$, $k=2$ and $(m_1,m_2)=(1,3)$. Then $B=\Z/9\Z\oplus(\Z/3\Z)^2$,
the cubic characters have valuation $2$, the characters of order nine
have valuation $6$, and four primes ramify.

The second result concerns a zero base Selmer group. It allows
every prime $p$ and uses weaker hypotheses on $E[p]$.

\begin{theorem}\label{zero}
Let $p$ be any prime and $E/\Q$ an elliptic curve with $E[p]$
irreducible over $\F_p$ and $\Sel_p(E/\Q)=0$. Put $t=v_p(\Tam)$ and
$q=p^k$. Assume Theorem 1.1 of \cite{B}.
\begin{enumerate}
\item For every $0\le m_1\le\cdots\le m_k$ there are infinitely many
pairwise linearly disjoint totally real cyclic fields $L$ of degree
$q$, split at $p$ and at the primes dividing $N$, such that every
character $\psi$ of $\Gal(L/\Q)$ of exact order $p^j$ satisfies
\[
 L(E,\psi,1)\ne0,\qquad v_j(\theta_\psi)=2m_j+\varphi(p^j)\,t .
\]
The number of ramified primes is $m_k$ if $m_1\ge2$ and $m_k+1$
otherwise.
\item Let $p=2$. For every curve in the sequence of
\cite[Theorem 1]{SF}, with at most one exception, and every $k\ge1$,
there is a set of primes $\ell\equiv1\bmod 2^k$ of positive upper
density with the following property. Every Dirichlet character $\psi$
of conductor $\ell$ and order $2^j$ with $1\le j\le k$ satisfies
$L(E,\psi,1)\ne0$ and $v_j(\theta_\psi)=2+2^{j-1}t$.
\item Let $p=2$ and $q=2^k$. For a finite list of curves and primes
$\ell_1,\ell_2,\ldots$, depending on the list and on $q$, as in
\cite[Corollary 6]{JT}, every nonempty
finite set $J$ and every cyclic field $L$ of degree $2^k$ totally
ramified at the $\ell_j$ with $j\in J$ and unramified at all other
finite primes, each curve $E$ in the list satisfies
$L(E,\psi,1)\ne0$ and $v_j(\theta_\psi)=2|J|+2^{j-1}t_E$ for every
character $\psi$ of $\Gal(L/\Q)$ of exact order $2^j$, $1\le j\le k$.
Here $t_E$ is the invariant $t$ of $E$.
\item Let $L/\Q$ be cyclic of degree $q$, split at the infinite place,
at $p$ and at the primes dividing $N$, with ramified primes
$v_1,\ldots,v_m$ of ramification indices $e_1,\ldots,e_m$. Suppose
that $E[e_i]$ is rational over $\Q_{v_i}$ and that $v_i$ has a unique
prolongation to $L$, for every $i$. Let $h$ be the number of $i$ with
$e_i=q$, and let $A$ be the kernel of the trace from the restriction
of scalars of $E$ from $L_1$ to $E$, with its isogeny $\pi$ as in
\cite[Section 1]{SS}. Then $\Sel_\pi(A/\Q)=0$ if and only if the
characters $\psi$ of order $p$ of $\Gal(L/\Q)$ satisfy
\[
 L(E,\psi,1)\ne0,\qquad v_1(\theta_\psi)=2h+(p-1)t .
\]
When this holds, every nontrivial character $\psi$ of $\Gal(L/\Q)$
has $L(E,\psi,1)\ne0$, and for $\psi$ of exact order $p^j$ the
valuation $v_j(\theta_\psi)$ is $\varphi(p^j)t$ plus twice the number
of $v_i$ ramified in $L_j$.
\end{enumerate}
\end{theorem}

Section~\ref{further} contains three further consequences. Corollary
\ref{counting} gives a lower bound in conductor order for the number
of cyclic fields of degree $p^k$ over a number field in which every
twist is nonvanishing. Corollary~\ref{rankone} records the rank when a
two-Selmer group has dimension one. Subsection~\ref{noupgrade} lists
the results of \cite{SR,S4,JT} that do not become rank statements.

Section~\ref{computations} tests the statements on exact central
values. The two quartic fields of \cite[Section 5]{SS} have the
predicted valuations $(2,2)$ and $(2,4)$. For the curve
$y^2+y=x^3-x^2-10x-20$ of conductor $11$ and $p=3$ we find cubic
fields with one ramified prime, of conductors $523$, $4483$ and
$8011$, in which the $3$-primary Tate--Shafarevich group is
$(\Z/3\Z)^2$ with trivial action (Corollary~\ref{oneprime}). The
earlier papers obtain one ramified prime over $\Q$ only for $p=2$.

What is new in this paper is the following: Theorems~\ref{main}
and~\ref{zero}, that is, the existence of non-minimal profiles in
towers, for small primes and for primes dividing the order of the
Tate--Shafarevich group, with the stated numbers of ramified primes;
Corollary~\ref{counting}; and the exact values of
Section~\ref{computations}. The norm formula is not new. In prime
degree with one ramified prime, Lemma~\ref{invariants} and
Proposition~\ref{trivial} overlap with \cite[Section 15]{A}, and the
group in Corollary~\ref{oneprime} follows from that section once the
central value is computed. Section~\ref{related} gives the details.

\subsection{What is taken as given}
We use the following statements from preprints released by OpenAI in
December 2026. We take them as given and do not re-prove or examine them.
\begin{itemize}
\item[{[F]}] \cite[Theorem 1.1]{F}, 19 December 2026. For every abelian
variety $A$ over a number field $K$ the group $\Sh(A/K)$ is finite.
\item[{[B]}] \cite[Theorem 1.1]{B}, 25 December 2026. For such $A$ and
$K$, with $r=\rk A(K)$, the function $L(A/K,s)/(s-1)^r$ continues to a
holomorphic function without zeros near $s=1$, and
\begin{equation}\label{bsd}
 \frac{L^{(r)}(A/K,1)}{r!}=\mathcal B(A/K)=
 \frac{\Omega_K(A)\,R_K(A)\,\#\Sh(A/K)}
      {\#A(K)_{\mathrm{tors}}\,\#A^\vee(K)_{\mathrm{tors}}}
 \prod_{v\nmid\infty}c_v(A).
\end{equation}
The period $\Omega_K(A)$ is defined in \cite[(1.2)]{A}. The regulator
$R_K(A)$ uses the height pairing summed over the places of $K$.
\item[{[A]}] \cite[Theorem 1.1]{A}, 25 December 2026. For a finite Galois
extension $F/K$ with group $G$ and a complex representation $\tau$ of
$G$, the function $L(A/K,\tau,s)$ is holomorphic near $s=1$ and its
order at $1$ is the multiplicity of $\tau$ in $A(F)\otimes\C$.
\item[{[Q]}] \cite[Theorem 1.1]{Q2}, 25 December 2026, the case $K=\Q$,
$\dim A=1$ of {[B]}, together with \cite[Theorem 1.1]{Q1}, 19 December 2026.
\end{itemize}
Theorem~\ref{main} uses {[F]} and {[B]}. Theorem~\ref{zero} uses {[B]}.
Corollary~\ref{counting} uses {[A]} over a general base field.
Corollary~\ref{rankone} uses {[F]}. Corollary~\ref{oneprime} and the
invariants in Table~\ref{cubic} use {[B]} and {[Q]}.

Without {[B]} nothing in this paper about $L$-values remains. What
remains are the statements about Selmer groups, ranks and
Tate--Shafarevich groups proved in \cite{PS,SS,SP,SC,SF,JT,S4,SR},
which do not depend on these preprints. Without {[F]}, the group
called $\Sh(E/\Q)[p^\infty]$ in Theorem~\ref{main} is only known as the
quotient of $\Sel_{p^\infty}(E/\Q)$ by its maximal divisible subgroup.
Statements from our own earlier papers are also used as stated there.
Those papers have not been peer reviewed.

The passage from Tate--Shafarevich groups to central values is the
norm formula of Proposition~\ref{norm}. It is not new. It is the
computation behind \cite[(13.2)]{A}, and it is
\cite[Theorem 13(11)]{DEW}, where it is conditional on the
Birch and Swinnerton-Dyer conjecture and further standard
conjectures. Section~\ref{related} compares
our statements with \cite{A} in detail.

\section{The norm formula}

\begin{lemma}\label{rational}
Let $\psi$ be an even primitive Dirichlet character of conductor $f$
prime to $N$. There are rational numbers $x(a)$, depending only on $E$
and on $a/f$ modulo $1$, such that
\[
 \theta_\psi=\sum_{a\in(\Z/f\Z)^\times}\bar\psi(a)\,x(a).
\]
In particular $\theta_\psi\in\Q(\psi)$ and
$\theta_{\sigma\circ\psi}=\sigma(\theta_\psi)$ for every automorphism
$\sigma$ of $\Q(\psi)$.
\end{lemma}
\begin{proof}
Let $f_E=\sum a_ne^{2\pi inz}$ be the newform of $E$ and, for rational
$x$, put $\Lambda(x)=-2\pi i\int_x^{i\infty}f_E(z)\,dz$. Since $\psi$ is
primitive, $\psi(n)g(\bar\psi)=\sum_a\bar\psi(a)e^{2\pi ian/f}$ for all
integers $n$. Hence
\[
 g(\bar\psi)\sum_n a_n\psi(n)e^{2\pi inz}
          =\sum_{a\bmod f}\bar\psi(a)\,f_E(z+a/f).
\]
The left side is $g(\bar\psi)$ times the newform of level $Nf^2$
attached to the twist, whose $L$-function is $L(E,\psi,s)$. Integrating
along the imaginary axis gives Birch's formula
\cite[Chapter I, Section 8]{MTT}
\[
 g(\bar\psi)L(E,\psi,1)=\sum_{a\bmod f}\bar\psi(a)\Lambda(a/f).
\]
The coefficients $a_n$ are real, so $\Lambda(-x)$ is the complex
conjugate of $\Lambda(x)$. As $\psi$ is even, pairing $a$ with $-a$
replaces $\Lambda(a/f)$ by its real part. By the theorem of Manin and
Drinfeld \cite{Man}, see \cite[Section 2.1]{Cr}, the modular symbol from
$a/f$ to $i\infty$ is a rational homology class, so $\Lambda(a/f)$ is a
rational combination of periods of $f_E$. The period lattice of
$f_E$ is commensurable with that of $\omega$, and the real part of an
element of a lattice stable under complex conjugation is half of a real
element of the lattice. Thus $x(a)=\operatorname{Re}\Lambda(a/f)/\Omega$
is rational.
\end{proof}

The next statement is \cite[(13.2)]{A} and \cite[Theorem 13(11)]{DEW},
extended to towers, to composite conductors and to the Tamagawa term.

\begin{proposition}[Norm formula]\label{norm}
Let $p$ be a prime and $E/\Q$ an elliptic curve with $E(\Q)[p]=0$.
Let $L/\Q$ be a totally real cyclic field of degree $p^k$, ramified
only at primes of good reduction, in which every prime dividing $N$
splits completely. Fix $1\le j\le k$, put $d=p^j$, and let $\psi$ be a
character of $\Gal(L/\Q)$ of exact order $d$. Assume
\emph{\cite[Theorem 1.1]{B}} for $E$ over $L_j$ and over $L_{j-1}$.
\begin{enumerate}
\item If $\rk E(L_j)>\rk E(L_{j-1})$, then $L(E,\psi,1)=0$.
\item If $\rk E(L_j)=\rk E(L_{j-1})=\rho$, then $L(E,\psi,1)\ne0$ and
\begin{equation}\label{normeq}
 \Nm_{\Q(\zeta_d)/\Q}(\theta_\psi)=
 p^{\rho}\cdot\frac{\#\Sh(E/L_j)}{\#\Sh(E/L_{j-1})}\cdot
 \Tam^{\varphi(d)}\cdot
 \left(\frac{\#E(L_{j-1})_{\mathrm{tors}}}
            {\#E(L_j)_{\mathrm{tors}}}\right)^{2}.
\end{equation}
The last factor is a $p$-adic unit, and
\begin{equation}\label{valuation}
 v_j(\theta_\psi)=\rho+v_p\bigl(\#\Sh(E/L_j)[p^\infty]\bigr)
   -v_p\bigl(\#\Sh(E/L_{j-1})[p^\infty]\bigr)+\varphi(d)\,v_p(\Tam).
\end{equation}
\end{enumerate}
\end{proposition}
\begin{proof}
Write $X_j$ for the set of characters of $\Gal(L/\Q)$ of exact order
$d$. It has $\varphi(d)=p^j-p^{j-1}$ elements, which are conjugate
under $\Gal(\Q(\zeta_d)/\Q)$. By Lemma~\ref{rational} the product of
$\theta_{\psi'}$ over $\psi'\in X_j$ is the norm in \eqref{normeq}.

\emph{Factorization.} For every character $\psi'$ of $\Gal(L/\Q)$ the
conductor is prime to $N$, so $L(E,\psi',s)$ is the $L$-function of a
newform and is entire. Its Euler factor at each prime is that of the
Tate module of $E$ twisted by $\psi'$ on inertia invariants. By the
Artin formalism
\[
 L(E/L_j,s)=\prod_{\psi'\ \mathrm{of}\ \Gal(L_j/\Q)}L(E,\psi',s),
 \qquad
 \prod_{\psi'\in X_j}L(E,\psi',s)=\frac{L(E/L_j,s)}{L(E/L_{j-1},s)} .
\]
By \cite[Theorem 1.1]{B} the numerator and the denominator on the right
vanish at $s=1$ to the orders $\rk E(L_j)$ and $\rk E(L_{j-1})$. If the
first is larger the product on the left vanishes at $1$. The factors
are conjugate up to nonzero Gauss sums by Lemma~\ref{rational}, so all
of them vanish. This proves the first assertion. If the ranks agree,
the quotient takes the value $\mathcal B(E/L_j)/\mathcal B(E/L_{j-1})$
at $s=1$, which is not zero. We compute the four factors of this ratio.

\emph{Periods.} Use $\omega$ in \cite[(1.2)]{A}. Each of the $p^j$ real
places of $L_j$ contributes $\Omega$. At a finite place the minimal
Weierstrass model over $\Z$ remains minimal: over a prime dividing $N$
the completion of $L_j$ is the completion of $\Q$, and at the other
places $E$ has good reduction. Hence
$\Omega_{L_j}(E)=D_j^{-1/2}\Omega^{p^j}$, with $D_j$ the discriminant of
$L_j$. By the conductor--discriminant formula $D_j/D_{j-1}$ is the
product of the conductors $f_{\psi'}$ over $\psi'\in X_j$. For even
$\psi'$ one has $g(\psi')g(\bar\psi')=f_{\psi'}$. If $d>2$ the set
$X_j$ is a union of pairs $\{\psi',\bar\psi'\}$, and if $d=2$ the Gauss
sum of the even quadratic character is the positive square root of its
conductor. In both cases
\[
 \prod_{\psi'\in X_j}g(\bar\psi')=(D_j/D_{j-1})^{1/2}.
\]
Thus the Gauss sums cancel the discriminants, and
$\Omega^{\varphi(d)}$ cancels the remaining periods.

\emph{Tamagawa numbers.} A prime dividing $N$ has $p^j$ places above it
in $L_j$, each with the same local field and Tamagawa number. The
ramified primes have good reduction. The product over $L_j$ is
$\Tam^{p^j}$, and the ratio is $\Tam^{\varphi(d)}$.

\emph{Torsion.} The group $E(L)[p]$ is a finite $p$-group on which the
$p$-group $\Gal(L/\Q)$ acts with fixed points $E(\Q)[p]=0$. Hence
$E(L)[p]=0$ and the torsion ratio is a $p$-adic unit.

\emph{Regulators.} The group $H=\Gal(L_j/L_{j-1})$ acts trivially on
$E(L_j)\otimes\Q$, because the ranks agree. For $P\in E(L_j)$ the map
$h\mapsto hP-P$ is a cocycle on $H$ with values in the torsion subgroup,
whose order is prime to $p$. It is a coboundary, so $P$ differs by a
torsion point from a point of $E(L_{j-1})$. The two Mordell--Weil
lattices modulo torsion coincide. Heights in \eqref{bsd} are summed
over the places of the field, so the regulators over $L_j$ and
$L_{j-1}$ are $p^{j\rho}$ and $p^{(j-1)\rho}$ times the regulator of this
lattice for the absolute height. The ratio is $p^\rho$.

Multiplying the four ratios gives \eqref{normeq}. The prime $p$ is
totally ramified in $\Q(\zeta_d)$, so
$v_j(\theta_\psi)=v_p(\Nm\theta_\psi)$, which gives \eqref{valuation}.
\end{proof}

\begin{remark}\label{entire}
The modularity of $E$ is used to know that each factor $L(E,\psi',s)$
is finite at $s=1$. Over a general base field one uses
\cite[Theorem 1.1]{A} instead.
\end{remark}

\section{Proof of Theorem 1}
We recall \cite[Theorem 1]{SP} for the base field $\Q$. Assume the
hypotheses on $E[p]$ in Theorem~\ref{main}. Let $D=\Q_p/\Z_p$ and write
$\Sel_{p^\infty}(E/\Q)=\Delta\oplus A$ with $\Delta\simeq D^\rho$
divisible and $A=\bigoplus_{i=1}^c\Z/p^{a_i}\Z$ finite. Then
$\Sh(E/\Q)[p^\infty]\simeq D^u\oplus A$ with $\rho=r+u$. Let $\Sigma$ be
a finite set containing the infinite place, the primes dividing $N$
and $p$. For $q=p^k$ and $d\mid q$ put
\[
 A_d=\bigoplus_{i=1}^c\Z/(dp^{a_i})\Z,\qquad B_d=(q/d)B,\qquad
 B=\bigoplus_{i=1}^m\Z/p^{b_i}\Z,\quad 1\le b_i\le k .
\]
The theorem states the following.
\begin{enumerate}
\item[(i)] If $L/\Q$ is cyclic of degree $q$ with trivial Galois action
on $\Sel_{p^\infty}(E/L)$, there is a $B$ as above such that for the
subfield $L_d$ of each degree $d\mid q$ the rank of $E(L_d)$ is $r$ and
$\Sh(E/L_d)[p^\infty]\simeq D^u\oplus A_d\oplus B_d\oplus B_d$.
\item[(ii)] Every $B$ occurs for infinitely many pairwise linearly
disjoint such $L$ split at $\Sigma$, with $E(L)=E(\Q)$. The ramification
indices are $p^{b_1},\ldots,p^{b_m}$ and $e$ further copies of $q$,
where $e=c/2$ if $c>0$ or at least two $b_i$ equal $k$, and $e=1$ if
$c=0$ and at most one $b_i$ equals $k$.
\item[(iii)] If $L$ is split at $\Sigma$ and satisfies (i), at least
$m+c/2$ primes ramify in $L$.
\end{enumerate}

\begin{proof}[Proof of Theorem~\ref{main}]
By \cite[Theorem 1.1]{F} the group $\Sh(E/\Q)[p^\infty]$ is finite.
Hence $u=0$, $\rho=r$ and $A=\Sh(E/\Q)[p^\infty]$ as in the statement.

Let $L$ be as in (i), ramified only at primes of good reduction and
split at the primes dividing $N$. For $d=p^j$ the group
$\Sh(E/L_d)[p^\infty]\simeq A_d\oplus B_d\oplus B_d$ is finite and
\[
 \frac{\#A_d}{\#A_{d/p}}=p^{c},\qquad
 \frac{\#B_d}{\#B_{d/p}}=p^{m_j},\qquad
 m_j=\#\{i:b_i\ge k-j+1\}.
\]
Indeed $\#B_d$ is the product over $i$ of $\max(1,p^{b_i+j-k})$. The
integers $m_j$ are nondecreasing in $j$, with $m_k=m$ and
$m_1=\#\{i:b_i=k\}$. The field $L$ is totally real since its degree is
odd, and $E(\Q)[p]=0$ by irreducibility. All layers have rank $r$.
Proposition~\ref{norm} applies with $\rho=r$ and gives $L(E,\psi,1)\ne0$
and
\[
 v_j(\theta_\psi)=r+c+2m_j+\varphi(p^j)\,t .
\]
This is \eqref{profile}. Since $A_d=\bigoplus_i\Z/p^{a_i+j}\Z$ and
$B_d=p^{k-j}B$, \eqref{layers} holds as well, once $B$ is written in
terms of the $m_j$: the number of $i$ with $b_i=k-j+1$ is $m_j-m_{j-1}$.
With (iii) this proves the third part of the theorem.

For the first two parts let $0\le m_1\le\cdots\le m_k$ be given and
define $B$ by the display in the theorem. Then
$\#\{i:b_i\ge k-j+1\}=m_j$. Apply (ii). The fields are split at
$\Sigma$ and ramified outside it. They are therefore real, ramified
only at primes of good reduction, tamely ramified, and split at $p$
and at the primes dividing $N$. Each is $L_\chi$ for an even primitive
character $\chi$ of order $p^k$ with squarefree conductor prime to $pN$
and trivial at these primes. The number of ramified primes is $m+e$
with $m=m_k$, and the condition that at least two $b_i$ equal $k$ is
$m_1\ge2$. The action on $\Sh(E/L_d)[p^\infty]$ is trivial because it
is trivial on the whole Selmer group. The computation of the preceding
paragraph gives \eqref{profile} and \eqref{layers}.
\end{proof}

\section{Prime degree and the proof of Theorem 2}\label{primedegree}

\subsection{Invariant Selmer classes}
The next lemma is not new. For one ramified prime and odd $p$ it is
\cite[(13.3)]{A} with $r=0$, proved there by the same argument.
Compare Graham \cite[Theorem 1(1)]{Gr}, who determines the invariant
part of $\Sh(E/L)[p^\infty]$ for $p\ge7$ and any number of ramified
primes under further hypotheses, among them $L(E,1)\ne0$. The
abstract of \cite{FP} uses the same count to obtain at least $p^2$
invariant Selmer classes when $E[p]\subset E(\F_q)$ at the ramified
prime $q$. The lemma is also the case of prime degree of the comparison formula \cite[(6)]{SP}, and
of \cite[(4)]{PS} when the local torsion is rational. We include the
short proof, which is valid for every prime.

\begin{lemma}\label{invariants}
Let $p$ be a prime and $E/\Q$ an elliptic curve with $E[p]$ irreducible
over $\F_p$ and $\Sel_p(E/\Q)=0$. Let $L/\Q$ be a totally real cyclic
field of degree $p$ in which $p$ and the primes dividing $N$ split
completely, with group $G$ and ramified primes $v_1,\ldots,v_m$. Then
\[
 \dim_{\F_p}\Sel_p(E/L)^G=\delta,\qquad
 \delta=\sum_{i=1}^m\dim_{\F_p}E(\F_{v_i})[p] .
\]
\end{lemma}
\begin{proof}
Put $V=E[p]$. As in the proof of Proposition~\ref{norm},
$E(L)[p]=0$, so inflation and restriction identify $H^1(\Q,V)$ with
$H^1(L,V)^G$. Let $c\in H^1(\Q,V)$. At a place of $L$ above $p$, above
a prime dividing $N$ or above infinity the local field is unchanged,
so the Kummer condition for the restriction of $c$ is the Kummer
condition for $c$. At a prime of good reduction other than $p$ the
Kummer condition is the unramified condition. If such a prime is
unramified in $L$, inertia is unchanged and the two conditions agree.
At $v_i$ the extension is tamely and totally ramified of degree $p$.
Inertia acts trivially on $V$, so the restriction of $c$ to inertia is
a homomorphism to a group killed by $p$. It vanishes on the inertia
group of $L$ at the place above $v_i$, which is the subgroup of index
$p$ of the tame quotient. Thus the restriction of every $c$ is
unramified there.

Therefore $\Sel_p(E/L)^G$ is the group of classes in $H^1(\Q,V)$
satisfying the Kummer conditions outside $T=\{v_1,\ldots,v_m\}$ and no
condition in $T$. The Kummer conditions are their own orthogonal
complements under local duality, and $V$ is self-dual by the Weil
pairing. By the formula of Wiles \cite[Theorem 2.18]{DDT}, applied to
this Selmer structure and to the usual one, the dimension of this
group exceeds that of the group with the zero condition in $T$ by
\[
 \sum_{v\in T}\bigl(\dim H^1(\Q_v,V)-\dim H^1_{\mathrm{ur}}(\Q_v,V)\bigr)
   =\sum_{v\in T}\dim H^0(\Q_v,V).
\]
Here we used the local Euler characteristic formula and local duality
at $v\ne p$, which give $\dim H^1(\Q_v,V)=2\dim H^0(\Q_v,V)$, and
$\dim H^1_{\mathrm{ur}}=\dim H^0$. The group with the zero condition
in $T$ is contained in $\Sel_p(E/\Q)=0$. Finally
$H^0(\Q_v,V)=E(\F_v)[p]$ by good reduction.
\end{proof}

\begin{proposition}\label{trivial}
Keep the hypotheses and notation of Lemma~\ref{invariants}, let $\chi$
be a faithful character of $G$ and $t=v_p(\Tam)$. Assume
\emph{\cite[Theorem 1.1]{B}} for $E$ over $L$ and over $\Q$. Then
$L(E,\chi,1)=0$ or
\[
 v_1(\theta_\chi)\ge\delta+(p-1)\,t .
\]
Equality holds if and only if $L(E,\chi,1)\ne0$ and $G$ acts trivially
on $\Sh(E/L)[p^\infty]$. In that case $\rk E(L)=0$ and
$\Sh(E/L)[p^\infty]\simeq(\Z/p\Z)^\delta$.
\end{proposition}
\begin{proof}
The rank of $E(\Q)$ is zero and $\Sh(E/\Q)[p]=0$, because
$\Sel_p(E/\Q)=0$. Suppose $L(E,\chi,1)\ne0$. By the first part of
Proposition~\ref{norm} the rank of $E(L)$ is zero, and by
\eqref{valuation}
\[
 v_1(\theta_\chi)-(p-1)t=v_p(\#M),\qquad M=\Sh(E/L)[p^\infty].
\]
The group $M$ is finite. The norm element of $\Z_p[G]$ acts on
$H^1(L,E)$ as restriction after corestriction, and corestriction maps
$M$ to $\Sh(E/\Q)[p^\infty]=0$. Hence $M$ is a module over the quotient
of $\Z_p[G]$ by the norm element. For odd $p$ this is the discrete
valuation ring $\Z_p[\zeta_p]$, with uniformizer the image of
$\sigma-1$ for a generator $\sigma$ of $G$ and residue field $\F_p$.
For $p=2$ it is $\Z_2$, with $\sigma$ acting as $-1$ and
$\sigma-1=-2$. So $M$ is a direct sum of $n$ cyclic modules of lengths
$e_1,\ldots,e_n\ge1$, and $v_p(\#M)=e_1+\cdots+e_n$.

The number $n$ is the dimension of the kernel of $\sigma-1$ on $M$,
that is, of $M^G$. The norm element acts on $M^G$ as multiplication by
$p$ and as zero, so $M^G\subseteq M[p]$. Since $E(L)$ is finite of
order prime to $p$, $M[p]=\Sel_p(E/L)$. Hence $n=\delta$ by
Lemma~\ref{invariants}. Therefore $v_p(\#M)\ge\delta$, with equality
exactly when all $e_i=1$, that is, when $\sigma-1$ kills $M$. In that
case $M\simeq\F_p^{\,\delta}$.
\end{proof}

For odd $p$, one ramified prime, surjective representation on $E[p]$
and $p$ prime to $\#\Sh(E/\Q)$ and to the orders of the component
groups, Proposition~\ref{trivial} is contained in the proof of
\cite[Corollary 15.3]{A}. That proof shows, for rank zero, that the
dual Selmer group over $L$ is killed by the norm element, needs
exactly $\delta$ generators and has length $v_1(\theta_\chi)$. It
needs no splitting hypothesis. What is added here is several ramified
primes, the prime $p=2$, the Tamagawa term and the weaker hypothesis
that $E[p]$ is irreducible.

\subsection{A lower bound and a parity}
For comparison we record what the same argument gives without any
hypothesis on the Selmer group over $\Q$.

\begin{proposition}\label{lower}
Let $p$ be an odd prime, $E/\Q$ an elliptic curve with $E(\Q)[p]=0$ and
$\chi$ an even character of order $p$ whose field $L$ is ramified only
at primes of good reduction and split at the primes dividing $N$. Put
$r=\rk E(\Q)$, $c=\dim_{\F_p}\Sh(E/\Q)[p]$ and $t=v_p(\Tam)$. Assume
\emph{\cite[Theorem 1.1]{B}}. Then $L(E,\chi,1)=0$, or
\[
 v_1(\theta_\chi)\ge r+c+(p-1)t
 \qquad\text{and}\qquad v_1(\theta_\chi)\equiv r \pmod 2 .
\]
\end{proposition}
\begin{proof}
Suppose $L(E,\chi,1)\ne0$. By Proposition~\ref{norm} the ranks of
$E(L)$ and $E(\Q)$ agree, and
\[
 v_1(\theta_\chi)=r+v_p(\#\Sh(E/L)[p^\infty])
        -v_p(\#\Sh(E/\Q)[p^\infty])+(p-1)t .
\]
Both groups are finite with perfect alternating Cassels--Tate
pairings \cite{Cas}, so both orders are squares. As $p-1$ is even,
this gives the congruence.

By the regulator step in the proof of Proposition~\ref{norm}, $E(L)$
is the sum of $E(\Q)$ and a finite group of order prime to $p$, and
$G=\Gal(L/\Q)$ acts trivially on the quotient of $E(L)$ by its torsion.
Hence $H^1(G,E(L))$ has no $p$-torsion, and restriction is injective on
$\Sh(E/\Q)[p^\infty]$. The Kummer conditions are preserved by trace
and by restriction of points, so \cite[Corollary 4.9]{MS2} applies:
restriction and corestriction are adjoint for the Cassels--Tate
pairings. A class
orthogonal to the image of corestriction therefore restricts to zero,
so corestriction from $\Sh(E/L)[p^\infty]$ to $\Sh(E/\Q)[p^\infty]$ is
surjective. Its kernel contains the restriction of $\Sh(E/\Q)[p]$,
because corestriction after restriction is multiplication by $p$.
This kernel has order at least $p^c$, and the quotient of the two
orders is the order of the kernel.
\end{proof}

\subsection{Proof of Theorem 2}
\begin{proof}[Proof of Theorem~\ref{zero}]
In every part $E(\Q)[p]=0$ by irreducibility and the fields are real.

\emph{Part} (1). By \cite[Theorem 1]{PS}, for every finite abelian
$p$-group $B=\bigoplus_{i=1}^m\Z/p^{b_i}\Z$ killed by $q$ there are
infinitely many pairwise linearly disjoint cyclic fields $L$ of degree
$q$, split at the infinite place, at $p$ and at the primes dividing
$N$, with $\rk E(L_d)=0$ and $\Sh(E/L_d)[p^\infty]\simeq B_d\oplus B_d$
for every $d\mid q$, where $B_d=(q/d)B$. They have $m$ ramified primes
if at least two $b_i$ equal $k$ and $m+1$ otherwise, all of good
reduction. Choose $B$ with $\#\{i:b_i\ge k-j+1\}=m_j$ as in the proof
of Theorem~\ref{main}. Proposition~\ref{norm} with $\rho=0$ gives the
claim, since $\#B_d/\#B_{d/p}=p^{m_j}$ for $d=p^j$.

\emph{Part} (2). By \cite[Theorem 1]{SF} each curve of the sequence,
with at most one exception, has $E[2]$ irreducible and
$\Sel_2(E/\Q)=0$, and for each $q=2^k$ there is a set of primes $\ell$
of positive upper density such that the subfield $L_{\ell,q}$ of degree
$q$ of the field of $\ell$th roots of unity splits completely at the
bad primes, at $2$ and at infinity, with $\rk E(L_{\ell,d})=0$ and
$\Sh(E/L_{\ell,d})[2^\infty]\simeq(\Z/d\Z)^2$ for every $d\mid q$. The
characters of conductor $\ell$ and order dividing $q$ are the
characters of $\Gal(L_{\ell,q}/\Q)$. The ratio of the orders at $d$ and
$d/2$ is $4$, and Proposition~\ref{norm} gives valuation
$2+\varphi(2^j)t$.

\emph{Part} (3). In \cite[Corollary 6]{JT} the primes $\ell_j$ split
completely in the field \cite[(3)]{JT}, which contains the roots of
unity of order $4q$ and the roots of order $4q$ of every bad prime of
every curve in the list. Hence every character of $2$-power order dividing $q$
on the units modulo $\ell_j$ is trivial at $-1$ and at these primes,
and the fields $L$ are real and split at the bad primes. The corollary
gives $\rk E(L_d)=0$ and
$\Sh(E/L_d)[2^\infty]\simeq(\Z/d\Z)^{2|J|}$ for every $d\mid q$ and
every curve in the list. The ratio of consecutive orders is
$2^{2|J|}$. Apply Proposition~\ref{norm}.

\emph{Part} (4). Write $B=\bigoplus_i\Z/e_i\Z$. By \cite[Theorem 1]{SS},
under the stated local conditions, $\Sel_\pi(A/\Q)=0$ is equivalent to
\begin{equation}\label{SSone}
 \rk E(L)=0\quad\text{and}\quad \Sh(E/L)[p^\infty]\simeq B\oplus B
 \ \text{with trivial action},
\end{equation}
and when these hold $\rk E(L_d)=0$ and
$\Sh(E/L_d)[p^\infty]\simeq B_d\oplus B_d$ for all $d\mid q$.

Suppose $\Sel_\pi(A/\Q)=0$. For $d=p^j$ the ratio $\#B_d/\#B_{d/p}$ is
$p$ to the number of $i$ with $e_i\ge pq/d$. This is the number of
$v_i$ ramified in $L_j$, since the inertia group at $v_i$ has image of
order $e_id/q$ or $1$ in $\Gal(L_j/\Q)$. Proposition~\ref{norm} gives
all the stated valuations. For $j=1$ the number is $h$.

Conversely suppose the characters of order $p$ have nonzero central
value of valuation $2h+(p-1)t$. The field $L_1$ is cyclic of degree
$p$, split at infinity, at $p$ and at the bad primes, and ramified
exactly at the $h$ primes $v_i$ with $e_i=q$. At these $E[p]$ is
rational, so $\delta=2h$ in Lemma~\ref{invariants}. By the equality
case of Proposition~\ref{trivial}, $\rk E(L_1)=0$ and
$\Sh(E/L_1)[p^\infty]\simeq(\Z/p\Z)^{2h}$ with trivial action. This is
\eqref{SSone} for the extension $L_1/\Q$ of degree $p$, whose ramified
primes have index $p$, rational $E[p]$ and unique prolongations.
The abelian variety and isogeny attached to $L_1/\Q$ in
\cite[Section 1]{SS} are the same $A$ and $\pi$, because they are
defined from the subfield of degree $p$. Hence \cite[Theorem 1]{SS}
for $L_1/\Q$ gives $\Sel_\pi(A/\Q)=0$.
\end{proof}

\section{Further consequences}\label{further}

\subsection{Counting fields in which all twists are nonvanishing}
Let $K$ be a number field, $E/K$ an elliptic curve, $p$ an odd prime
with $E[p]$ irreducible over $\F_p$ and $q=p^k$. As in \cite{SC}, count
cyclic extensions $L/K$ of degree $q$, unramified above $p$ and at the
bad places of $E$, by the absolute norm of the conductor. Let $N(X)$ be
the number with norm at most $X$ and $N_0(X)$ the number of those for
which the restriction $\Sel_p(E/K)\to\Sel_p(E/L)$ is surjective.
By \cite[Theorem 1]{SC},
\[
 N(X)\sim C\,X(\log X)^{W-1},\qquad
 N_0(X)\sim C_0\,X(\log X)^{a-1}(\log\log X)^{m}
\]
with explicit positive constants $C,C_0$, real numbers $0<a<W$ and an
integer $m\ge0$ defined in \cite[Section 1.1]{SC}.

\begin{corollary}\label{counting}
Assume \emph{\cite[Theorem 1.1]{A}}. Let $N_{\mathrm{nv}}(X)$ be the
number of the extensions $L/K$ counted by $N(X)$ such that
$L(E/K,\chi,1)\ne0$ for every nontrivial character $\chi$ of
$\Gal(L/K)$. Then
\[
 N_{\mathrm{nv}}(X)\ge N_0(X).
\]
If $K=\Q$ and the Galois
representation on $E[p]$ is surjective, then with $r=\rk E(\Q)$ and
$c=\dim_{\F_p}\Sh(E/\Q)[p]$
\[
 \liminf_{X\to\infty}\
 \frac{N_{\mathrm{nv}}(X)}{N(X)}\,
 (\log X)^{kp/(p^2-1)}(\log\log X)^{-(r+c)}>0 .
\]
\end{corollary}
\begin{proof}
Let $L$ be counted by $N_0(X)$. By \cite[Proposition 3]{SC} the rank of
$E(L)$ equals the rank of $E(K)$. Hence $E(L)\otimes\C=E(K)\otimes\C$
is a trivial representation of $\Gal(L/K)$ and no nontrivial character
occurs in it. By \cite[Theorem 1.1]{A} the function $L(E/K,\chi,s)$ is
holomorphic at $1$ of order zero. This proves the first inequality.
For $K=\Q$ and surjective image, \cite[Section 1]{SC} gives
$N_0(X)/N(X)\sim C'(\log X)^{-kp/(p^2-1)}(\log\log X)^{s}$ with $C'>0$
and $s=\dim_{\F_p}\Sel_p(E/\Q)$. As $E(\Q)[p]=0$, the Kummer sequence
gives $s=r+c$.
\end{proof}

For $K=\Q$ one can replace \cite[Theorem 1.1]{A} by
\cite[Theorem 1.1]{B}, by Remark~\ref{entire}. The bound is a lower
bound: surjectivity of restriction is sufficient for nonvanishing of
all twists, and we do not know that it is necessary.

\subsection{Selmer dimension one}
\begin{corollary}\label{rankone}
Assume \emph{\cite[Theorem 1.1]{F}}. Let $K$ be a number field and
$E/K$ an elliptic curve with $E(K)[2]=0$. If
$\dim_{\F_2}\Sel_2(E/K)=1$, then $\rk E(K)=1$ and
$\Sh(E/K)[2^\infty]=0$. In particular, in the families of
\cite[Theorems 5 and 6]{S4} every quadratic twist with two-Selmer
dimension one has rank exactly one.
\end{corollary}
\begin{proof}
The Kummer sequence gives
$\dim\Sel_2(E/K)=\rk E(K)+\dim\Sh(E/K)[2]$, as there is no two-torsion.
The group $\Sh(E/K)[2^\infty]$ is finite and carries a perfect
alternating pairing \cite{Cas}, so it is the sum of two isomorphic
groups and $\dim\Sh(E/K)[2]$ is even. In \cite[Theorems 5 and 6]{S4}
the two-division field is cyclic cubic, so no twist has rational
two-torsion.
\end{proof}

By \cite[Theorem 5]{S4} the possible dimensions in those families are
the integers of a fixed parity in an explicit interval. When the base
dimension is odd and the interval contains $1$, this gives twists of
rank one with a prescribed number $N$ of ramified primes split in the
two-division field and at most one further inert prime. Over $\Q$,
when the cubic field has odd narrow class number, it gives twists by
a product of exactly that many primes \cite[Theorem 6]{S4}.
The deduction of rank one from Selmer dimension one and finiteness is
standard. It is the argument by which Mazur and Rubin \cite{MR10}
pass from Selmer rank one to rank one under a parity hypothesis on
Tate--Shafarevich groups.

\subsection{What does not upgrade}\label{noupgrade}
The following results of our earlier papers remain statements about
Selmer groups after the inputs of the introduction are granted.
\begin{itemize}
\item \cite[Theorems 1, 4, 7 and 8]{SR}. These concern the Selmer
groups of the dual isogenies $\widehat\phi$ of curves with a rational
two-isogeny $\phi$. The rank is bounded by the sum of the dimensions
of the Selmer groups of $\phi$ and $\widehat\phi$ minus two, and the
Selmer group of $\phi$ is not computed there.
\item \cite[Theorems 1, 7, 11 and 12, Corollary 8]{S4}. These compare
the two-Selmer dimensions of two curves under a common twist and give
growth rates of the difference. With finite Tate--Shafarevich groups a
Selmer dimension $s$ still only gives a rank in
$\{s-\tau,s-\tau-2,s-\tau-4,\ldots\}$, where
$\tau=\dim_{\F_2}E(K)[2]$, so a large difference of dimensions does
not give a difference of ranks.
\item \cite[Theorems 1, 2, 9 and 10]{JT}. The dimensions there are even.
An entry equal to zero gives rank zero, which was already
unconditional, and nonvanishing of the central value of that twist by
\cite[Theorem 1.1]{Q1}. An entry $2n\ge2$ gives rank in
$\{0,2,\ldots,2n\}$. The papers contain no information on the
Cassels--Tate pairing of these Selmer groups, which would be needed
to decide.
\item \cite[Theorem 2]{SP} and \cite[Theorem 2]{SC}. The densities
and limiting laws there concern the module structure of Selmer groups.
Granting {[F]}, the divisible corank is the rank and the finite part is
the Tate--Shafarevich group. On the set counted in
\cite[Theorem 2]{SP} all twists have the minimal valuation
$r+c+\varphi(p^j)t$ of Theorem~\ref{main}, so the density there is a
lower bound for the density of minimal valuation. We do not know that
minimal valuation forces trivial action, and leading terms of
$L$-functions do not see the module structure.
\end{itemize}

\section{Exact central values}\label{computations}

\subsection{Method}
By Lemma~\ref{rational}, $\theta_\psi$ is a finite sum of values of the
plus modular symbol of $E$, normalized so that the symbol from $i\infty$
to $0$ is $L(E,1)$ divided by the least positive real period. We
evaluate it exactly with the modular symbol routines of PARI/GP
\cite{PARI} and obtain $\theta_\psi$ as an element of
$\Q[x]/\Phi_d(x)$. The normalization was checked against numerical
values of $g(\bar\psi)L(E,\psi,1)/\Omega$ to twenty decimal digits at
conductors $13$ and $17$, and through the twisted curves at
conductors $2689$ and $19993$. The scripts and their output are in the
folder \texttt{cert} accompanying this paper. Their correctness
depends on that of the PARI/GP library. The statements of this
subsection and of Proposition~\ref{values} are computations and assume
none of the inputs {[F]}, {[B]}, {[A]}, {[Q]}.

\begin{proposition}\label{values}
\begin{enumerate}
\item Let $E_0:y^2=x^3+3x^2-18x-27$, of conductor $1764$, with
$\Tam=1$, trivial torsion and $L(E_0,1)=\Omega$. The values $\theta$
for the characters of the two quartic fields of
\cite[Section 5]{SS} are those of Table~\ref{quartic}.
\item For $E_0$ and each of the $60$ primes $\ell\equiv1\bmod168$
below $30000$, let $\theta_\ell$ be the value for the quadratic
character of conductor $\ell$ and $s_\ell$ the dimension of the
two-Selmer group of the quadratic twist of $E_0$ by $\ell$. Then
$\theta_\ell$ is an integer, and the pairs $(v_2(\theta_\ell),s_\ell)$
are $(2,0)$ for $30$ primes, $(4,2)$ for $13$, $(6,2)$ for $8$,
$(8,2)$ for one, and $\theta_\ell=0$ with $s_\ell=2$ for $8$ primes.
\item Let $E_{11}:y^2+y=x^3-x^2-10x-20$,
$E_{17}:y^2+xy+y=x^3-x^2-x-14$, $E_{37}:y^2+y=x^3-x$ and
$E_{681}:y^2+xy=x^3+x^2-1154x-15345$, of conductors $11$, $17$, $37$
and $681$. For each curve take the primes $\ell\equiv1\bmod3$ of good
reduction below $12000$, $4000$, $4000$ and $2500$ respectively. There
are $711$, $271$, $270$ and $178$ of them. Let $\theta$ be the value for
a cubic character of conductor $\ell$, $\nu=v_1(\theta)$ and
$\delta=\dim_{\F_3}E(\F_\ell)[3]$. The numbers of primes with each pair
$(\delta,\nu)$ are those of Table~\ref{cubic}.
\item For $E_{11}$ and
$\ell\in\{523,4483,8011\}$ one has $\delta=2$, the primes $3$ and $11$
are cubes modulo $\ell$, and $\theta=15,15,60$ respectively, so
$\nu=2$. For $E_{17}$ and $\ell=2287$ one has
$\delta=2$, the primes $3$ and $17$ are cubes modulo $\ell$, and
$\theta=12$, so $\nu=2$.
\end{enumerate}
\end{proposition}

\begin{table}[ht]
\centering
\begin{tabular}{llrll}
\toprule
conductor & order of $\psi$ & $\theta_\psi$ & norm of $\theta_\psi$ & $2$-adic valuation\\
\midrule
$19993$ & $2$ & $4$ & $2^2$ & $2$\\
$19993$ & $4$ & $170$ & $2^2\cdot5^2\cdot17^2$ & $2$\\
$2689$ & $2$ & $4$ & $2^2$ & $2$\\
$110249=41\cdot2689$ & $4$ & $756$ & $2^4\cdot3^6\cdot7^2$ & $4$\\
\bottomrule
\end{tabular}
\caption{Exact values for the curve $E_0$. The quartic field of conductor $110249$ has quadratic subfield of conductor $2689$.}\label{quartic}
\end{table}

\begin{table}[ht]
\centering
\begin{tabular}{lcccl}
\toprule
curve & $r$ & $c$ & $\delta$ & number of primes for each value of $\nu$\\
\midrule
$E_{11}$ & $0$ & $0$ & $0$ & $\nu=0$: $454$\\
 & & & $1$ & $2$: $147$,\ \ $4$: $50$,\ \ $6$: $9$,\ \ $8$: $4$,\ \ $\infty$: $19$\\
 & & & $2$ & $2$: $19$,\ \ $4$: $5$,\ \ $6$: $2$,\ \ $8$: $1$,\ \ $\infty$: $1$\\
\midrule
$E_{17}$ & $0$ & $0$ & $0$ & $\nu=0$: $170$\\
 & & & $1$ & $2$: $59$,\ \ $4$: $17$,\ \ $6$: $4$,\ \ $\infty$: $11$\\
 & & & $2$ & $2$: $7$,\ \ $4$: $1$,\ \ $6$: $1$,\ \ $\infty$: $1$\\
\midrule
$E_{37}$ & $1$ & $0$ & $0$ & $1$: $118$,\ \ $3$: $41$,\ \ $5$: $6$,\ \ $7$: $2$,\ \ $\infty$: $7$\\
 & & & $1$ & $1$: $63$,\ \ $3$: $18$,\ \ $5$: $4$,\ \ $7$: $1$,\ \ $9$: $1$,\ \ $\infty$: $3$\\
 & & & $2$ & $3$: $4$,\ \ $5$: $1$,\ \ $\infty$: $1$\\
\midrule
$E_{681}$ & $0$ & $2$ & $0$ & $2$: $79$,\ \ $4$: $28$,\ \ $6$: $7$,\ \ $\infty$: $9$\\
 & & & $1$ & $2$: $28$,\ \ $4$: $11$,\ \ $6$: $6$,\ \ $\infty$: $2$\\
 & & & $2$ & $2$: $6$,\ \ $6$: $1$,\ \ $8$: $1$\\
\bottomrule
\end{tabular}
\caption{Cubic characters of prime conductor, $p=3$. An entry $a$: $n$ means that $n$ primes have $\nu=a$, and $\nu=\infty$ means $\theta=0$. For all four curves $t=0$ and the representation on $E[3]$ is surjective.}\label{cubic}
\end{table}

In Table~\ref{cubic} the invariants $r$ and $c$ are those given by the
leading coefficient of $L(E,s)$ at $1$ and \cite[Theorem 1.1]{Q2}. For
$E_{681}$ the value $L(E,1)/\Omega$ is $9/4$ with $\Tam=4$ and four
rational torsion points, so the Tate--Shafarevich group has order
nine. For $E_{37}$ the rank is one, $L'(E,1)$ equals $\Omega$ times the
canonical height of the point $(0,0)$ to twenty digits, and this point
is not divisible by $3$ in $E(\Q)$, so the order of the
Tate--Shafarevich group is prime to $3$. For
$E_{11}$ we also computed the twelve cubic characters
of conductor $\ell_1\ell_2$ with
$\ell_1<\ell_2$ in $\{337,523,1087,2437\}$, all four primes having
$\delta=2$. Eight have $\nu=4$ and four have $\nu=6$.

\subsection{Comparison with the predictions}
The statements of this subsection assume the inputs named in each.

\emph{The quartic fields.} By \cite[Section 5]{SS}, the quartic field
of conductor $19993$ has rank zero and
$\Sh(E_0/L)[2^\infty]\simeq(\Z/4\Z)^2$, with $(\Z/2\Z)^2$ over the
quadratic subfield. The field of conductor $110249$ has
$(\Z/4\Z)^2\oplus(\Z/2\Z)^2$, again with $(\Z/2\Z)^2$ over the
quadratic subfield. Both fields are real and split at $2$, $3$ and
$7$. Given {[B]}, Proposition~\ref{norm} predicts valuations $(2,2)$
and $(2,4)$ at the two layers. Table~\ref{quartic} agrees. Conversely,
given {[B]}, the norm $2^2\cdot5^2\cdot17^2$ and \eqref{normeq} show that
$5^2\cdot17^2$ divides the order of $\Sh(E_0/L)$ for the quartic field
of conductor $19993$. This is the phenomenon studied in \cite{DEW}.

\emph{The quadratic layer.} The primes $\ell\equiv1\bmod168$ are those
for which the real quadratic field of conductor $\ell$ splits at $2$,
$3$ and $7$ and $E_0[2]$ is rational modulo $\ell$. For these,
Theorem~\ref{zero}(4) with $q=2$ and $h=1$ says, given {[B]}, that
$v_2(\theta_\ell)=2$ if and only if the two-Selmer group of the twist
vanishes. Here $\Sel_\pi(A/\Q)$ is that Selmer group
\cite[Section 1]{SS}. The second part of Proposition~\ref{values}
agrees in all $60$ cases. In this test the two sides are computed
independently, one from modular symbols and one by descent.

\emph{Cubic characters.} Given {[B]}, Proposition~\ref{lower} predicts
$\nu\ge r+c$ and $\nu\equiv r$ modulo $2$ whenever $\theta\ne0$, and
for $r=c=0$ Proposition~\ref{trivial} predicts $\nu\ge\delta$. Every
entry of Table~\ref{cubic} agrees. For the curve of conductor $681$
no twist has valuation zero. In these scans the cubic fields are not
required to split at the bad primes and at $3$. The Tamagawa numbers
of the four curves are prime to $3$, and an unramified extension does
not change the component groups, so the Tamagawa numbers over the
cubic field are prime to $3$ as well. This does not affect the
valuations, but Propositions~\ref{lower} and~\ref{trivial} as stated
apply only to the primes $\ell$ at which the bad primes and $3$ are
cubes.

\begin{corollary}\label{oneprime}
Assume \emph{\cite[Theorem 1.1]{B}} and \emph{\cite[Theorem 1.1]{Q2}}.
Let $E$ be the curve $y^2+y=x^3-x^2-10x-20$ of conductor $11$ and $L$
the cyclic cubic field of conductor $523$, $4483$ or $8011$. Then
\[
 \rk E(L)=0,\qquad \Sh(E/L)[3^\infty]\simeq(\Z/3\Z)^2
\]
with trivial Galois action. The same holds for the curve
$y^2+xy+y=x^3-x^2-x-14$ of conductor $17$ and the cubic field of
conductor $2287$.
\end{corollary}
\begin{proof}
For both curves the three-division polynomial has Galois group the
symmetric group on four letters, so the representation on $E[3]$ is
surjective. The values $L(E,1)/\Omega$ are $1/5$ and $1/4$, the
Tamagawa products are $5$ and $4$ and the torsion orders are $5$ and
$4$. By \cite[Theorem 1.1]{Q2} the rank is zero and the
Tate--Shafarevich group is trivial, so $\Sel_3(E/\Q)=0$ and $t=0$. By
the fourth part of Proposition~\ref{values} the cubic field is split
at $3$ and at the bad prime, $\delta=2$ and $v_1(\theta_\chi)=2$. This
is the equality case of Proposition~\ref{trivial}.
\end{proof}

The deduction in this proof also follows from
\cite[Corollary 15.3]{A}, by the paragraph after
Proposition~\ref{trivial}. That route needs no
splitting hypothesis, so it gives the same conclusion at all $19$
primes with $(\delta,\nu)=(2,2)$ for $E_{11}$ in Table~\ref{cubic}, and
at the $7$ such primes for $E_{17}$. The new content of
Corollary~\ref{oneprime} is the exact central values.

In the language of \cite{PS,SS} these fields realize $B=\Z/3\Z$ with
a single ramified prime. The construction of \cite[Theorem 1]{PS} uses
two primes in this case, and one ramified prime over $\Q$ is obtained
in \cite{SS,SF} only for $p=2$. The nonvanishing of $\theta_\chi$
already gives $\rk E(L)=0$ without {[B]}, by the theorem of Kato
\cite{Kato}.

\section{Related work}\label{related}

\subsection{The Artin twists paper}
The paper \cite{A} contains the following results on valuations of
$\theta_\psi$.
\begin{itemize}
\item \cite[Theorem 13.4 and Corollary 13.5]{A}. Let $\ell$ be an odd
prime dividing neither $\#\Sh(E/\Q)$ nor any geometric component
number of the N\'eron model, with surjective representation on
$E[\ell]$, and $\psi$ of order $\ell$ and prime conductor. Then
$v(\theta_\psi)\ge r$, with equality if and only if the $\ell$-Selmer
group over the field of $\psi$ has dimension $r$, and otherwise
$v(\theta_\psi)\ge r+2$. The density of equality among prime conductors
is computed. Equation (13.3) there gives the dimension of the
invariant $\ell$-Selmer classes.
\item \cite[Theorem 14.1 and Lemma 14.2]{A}. For finitely many abelian
varieties and $\ell$ sufficiently large there is a Chebotarev set of
prime conductors at which adjoining the subfield of $\ell$-power degree
adds no points and no $\ell$-primary Tate--Shafarevich classes. All
twists of $\ell$-power order at these conductors are nonvanishing.
Lemma 14.2 propagates minimal Selmer dimension through the
$\ell$-power layers for every odd $\ell$ as in Theorem 13.4 with
$E(\Q)[\ell]=0$. On the Selmer side, Shaibat \cite{Sh} obtains for
$p\ge5$ a set of primes of positive density at which the rational
points are unchanged in the tower and each finite elementary divisor
of the Selmer group is multiplied by $p^j$ at layer $j$.
\item \cite[Proposition 15.1, Corollaries 15.2 and 15.3]{A}. In prime
degree and prime conductor, under the hypotheses of Theorem 13.4, the
Selmer dual over the field of $\psi$ and the $\ell$-primary
Tate--Shafarevich group are described by a list of lengths with sum
$v(\theta_\psi)$, and the Fitting ideals of the Selmer duals are
computed at every conductor.
\item \cite[Theorems 16.2 and 16.3]{A}. For one fixed curve of rank
one, every prime $p$ and prime conductors with no local $p$-torsion, a
single central value determines the Selmer module of a trace kernel.
\item \cite[Corollary 16.5]{A}. Every finite abelian $p$-group is the
$p$-primary Tate--Shafarevich group of an abelian variety over $\Q$,
namely a twist of a power of that fixed curve.
\end{itemize}
These results determine or bound the groups in prime degree at prime
conductor, for $\ell$ not dividing $\#\Sh(E/\Q)$ or the component
numbers. In $\ell$-power towers they treat the minimal case, or a
fixed curve. They contain no existence statement for non-minimal
valuations. Relative to them, the following points of
Theorems~\ref{main} and~\ref{zero} are new.
\begin{itemize}
\item Non-minimal profiles. Every sequence
$0\le m_1\le\cdots\le m_k$ is realized, with different values at
different layers of the tower, together with the classification under
trivial action for fields ramified at primes of good reduction and
split at the bad primes.
\item The prime may be small, may divide $\#\Sh(E/\Q)$ and the
Tamagawa product, and may be $2$ when the base Selmer group is zero.
The terms $c$ and $\varphi(p^j)t$ record this.
\item Support. The number of ramified primes is $m_k+c/2$ or one more.
Under the splitting condition this number is optimal, except when
$c=0$ and $m_1=1$, where one prime fewer is not excluded and does
occur (Corollary~\ref{oneprime}).
\end{itemize}
The existence of these profiles comes entirely from the Selmer
constructions of \cite{PS,SS,SP,SF,JT}. The step to $L$-values is
Proposition~\ref{norm}. We do not obtain arbitrary finite abelian
$p$-groups as in \cite[Corollary 16.5]{A}. Our groups are the doubles
forced by the alternating pairing, for the elliptic curve itself over
a cyclic field.

The statements of Section~\ref{primedegree} in prime degree are closer to \cite{A}.
For one ramified prime and odd $p$, Lemma~\ref{invariants} is
\cite[(13.3)]{A} with $r=0$, and Proposition~\ref{trivial} is contained
in the proof of \cite[Corollary 15.3]{A}, as explained after
Proposition~\ref{trivial}. Graham \cite[Theorem 1]{Gr} determines the
invariant part of $\Sh(E/L)[p^\infty]$ in cyclic fields of $p$-power
degree for $p\ge7$ and $L(E,1)\ne0$ under further hypotheses, and
constructs fields ramified at $p$ realizing each possible invariant
part. Consequently the group in Corollary~\ref{oneprime} follows from
\cite{A} once the central value is known.

\subsection{Formulas conditional on the conjecture}
Dokchitser, Evans and Wiersema \cite{DEW} derive consequences of the
Birch and Swinnerton-Dyer conjecture for the numbers $\theta_\psi$.
Their Theorem 13(11) is the norm formula, up to sign and under
further standard conjectures. They do not prescribe
valuations or treat towers. Maistret and Shukla \cite{MS} conjecture
a relation between the factorization of $\theta_\psi$ and the Galois
module structure of the Tate--Shafarevich group, with numerical
evidence in degree five. Proposition~\ref{trivial} and
\cite[Corollary 15.3]{A} are statements of this kind in the simplest
case.

\subsection{Congruences}
For a character $\chi$ of order $p$ and prime conductor $\ell$ the
action of the Hecke operator at $\ell$ on modular symbols gives the
classical congruence
\[
 \theta_\chi\equiv -\#E(\F_\ell)\cdot\frac{L(E,1)}{\Omega}
 \pmod{1-\zeta_p}
\]
when the modular symbols are $p$-integral. See Mazur and Tate
\cite{MT}, Fearnley, Kisilevsky and Kuwata \cite[Theorem 3.5]{FKK},
Kisilevsky and Nam \cite{KN} and Angdinata \cite{Ang}, who
determines the residues of cubic twists. Consequently the statement
that $\nu=0$ exactly when $\delta=0$, visible in Table~\ref{cubic} for
$r=c=0$, is unconditional and is not ours. The lower bound
$v(\theta_\chi)\ge r$ is in the direction of the refined conjectures
of \cite{MT}. The content of Theorems~\ref{main} and~\ref{zero} begins
at the second order, where the valuation is positive and prescribed
exactly.

\subsection{Ranks of twists}
Mazur and Rubin \cite{MR10} construct twists with prescribed two-Selmer
rank and deduce twists of rank one under a parity hypothesis on
Tate--Shafarevich groups. Corollary~\ref{rankone} is this deduction
with the hypothesis supplied by {[F]}.

\section{Open questions}
\begin{enumerate}
\item One ramified prime for odd $p$. Let $E/\Q$ and odd $p$ satisfy
the hypotheses of Theorem~\ref{zero}. Are there infinitely many primes
$\ell$ such that the field of degree $p$ and conductor $\ell$ has
$\Sh(E/L)[p^\infty]\simeq(\Z/p\Z)^2$ with trivial action and rank
zero? Corollary~\ref{oneprime} gives examples. In Table~\ref{cubic},
$19$ of the $28$ primes with $\delta=2$ for the curve of conductor $11$
have $\nu=2$, and $7$ of $10$ for the curve of conductor $17$. A
positive proportion of the primes splitting completely in $\Q(E[p])$
seems likely. By Theorem~\ref{zero}(4) the question is whether
$\Sel_\pi(A/\Q)$ vanishes infinitely often, or equivalently whether
$\theta_\chi$ is infinitely often not divisible by
$(1-\zeta_p)^{3+(p-1)t}$, at such primes in whose field $p$ and the bad
primes split.
\item A converse for Corollary~\ref{counting}. Suppose the bad primes
split in $L$ and every layer has the minimal valuation
$r+c+\varphi(p^j)t$. Is restriction on $p$-Selmer groups surjective?
The count of \cite[Theorem 1]{SC} is over fields unramified at the bad
places. A positive answer would give an asymptotic formula for the
number of characters all of whose valuations are minimal only in the
family of fields split at the bad primes, once the count is carried
out for that family.
\item Fitting ideals beyond prime degree and prime conductor. In prime
degree and prime conductor, for $\ell$ prime to $\#\Sh(E/\Q)$ and to the
component numbers, \cite[Corollary 15.3]{A} computes the Fitting ideal
of the Selmer dual over the group ring. With $I$ the augmentation
ideal, $N$ the norm element and $\nu=v(\theta_\psi)$, it is $I^\nu$ if
$r>0$, generated by the element of augmentation zero with character
values $\theta_\psi$, and it is $(I^\nu,N^d)$ if $r=0$, where $d$ is
our $\delta$. According to its abstract, Fern\'andez Paniagua
\cite{FP} shows without assuming the conjecture, in degree $p$ at a
prime $q$ with $E[p]\subset E(\F_q)$ and $v_p(q-1)=1$ and under
hypotheses that include $L(E,1)\ne0$, that the Mazur--Tate element,
when it is $p$-integral, does not lie in the Fitting ideal of the
Selmer group, and proposes a modified element.
What remains is towers, composite conductors, and primes dividing
$\#\Sh(E/\Q)$ or the Tamagawa product. In the towers of
Theorems~\ref{main} and~\ref{zero} the Selmer modules are known
exactly and have trivial action, so their Fitting ideals are explicit.
How are they related to the elements of the group ring with character
values $\theta_\psi$? The integral equivariant statement is the part
left open in \cite[Section 1.2]{A}. The method of
Section~\ref{computations} computes the analytic side exactly.
\end{enumerate}

\section*{Acknowledgment}
The author used AI tools to perform computations and help draft the paper.

\end{document}